\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.7cm,headheight=14pt]{geometry}
\usepackage{mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black,pdfauthor={Juan Chen, Ren Hu, Feifei Qu}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\B}{\mathbb B}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\Eng}{Engli\v{s}}
\newcommand{\Hol}{\mathcal O}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Bl}{\mathcal B}
\newcommand{\dV}{\,dV}
\newcommand{\dmu}{\,d\mu}
\newcommand{\dd}{\partial}
\newcommand{\db}{\bar\partial}
\DeclareMathOperator{\tr}{tr}
\hypersetup{pdftitle={Cancellation in invariant differential tests for Bloch and Q-spaces}}
\title[Cancellation in invariant differential tests]
{Cancellation in invariant differential tests for Bloch and $Q$-spaces}
\author[Juan Chen]{Juan Chen}
\address[Juan Chen]{Tianjin Sino-German University of Applied Sciences,
  Tianjin 300350, China}
\email[Juan Chen]{\href{mailto:chenjuan@tsguas.edu.cn}{chenjuan@tsguas.edu.cn
}}
\author[Ren Hu]{Ren Hu}
\address[Ren Hu]{School of Computing and Information Technology,
  Great Bay University, University Road No. 16, Dongguan 523000, China}
\address[Ren Hu]{Tsinghua Shenzhen International Graduate School,
  Tsinghua University, Xili University Town, Nanshan District,
  Shenzhen 518055, Guangdong, China}
\email[Ren Hu]{\href{mailto:renhu@gbu.edu.cn}{renhu@gbu.edu.cn}}
\author[Feifei Qu]{Feifei Qu}
\address[Feifei Qu]{School of Science, Tianjin University of Technology
  and Education, Tianjin 300222, China}
 \email[Feifei Qu]{\href{mailto:qufeifei1025@163.com}{qufeifei1025@163.com}}
\thanks{Feifei Qu is the corresponding author.}
\date{1 January 2027}
\subjclass[2020]{Primary 32A37, 32M15; Secondary 30H25, 30H30}
\keywords{Invariant Laplacian, Bloch space, $Q$-spaces, bounded symmetric
domains, holomorphic functions}
\begin{document}

\begin{abstract}
For an invariant differential operator $L$ and a holomorphic function $f$, we study the size of $L(|f|^2)$ using two tests. One takes the supremum of its absolute value. The other integrates that absolute value against a weight and takes the supremum over automorphic translates of $f$. On the disc the weighted tests for the invariant Laplacian $D$ and its square are comparable for every real exponent. On the complex unit ball of dimension $d$ let $L=P(D)$ with $P$ a nonzero complex polynomial. If $P(0)\ne0$, both tests are comparable to those for the identity. If $P(0)=0$, they are comparable to those for $D$ unless $P(\sigma_d)=0$, where $\sigma_1=2$ and $\sigma_d=1-d$ for $d>1$. In the exceptional case both finiteness classes fail to be closed under addition. The failure of additivity persists for every nonzero $\sigma$-finite positive Borel measure. On irreducible bounded symmetric domains we characterize additivity for nonzero finite positive measures by recovery of the individual polynomial components. We describe the null class by linear differential systems. On each square matrix ball of size at least two we exhibit a single operator and two null functions whose sum has infinite test for that operator at every real weight. A formal verification of the main results in Lean is also provided.
\end{abstract}
\maketitle

\section{Introduction}

Let $D=(1-|z|^2)^2\partial_z\partial_{\bar z}$ on the unit disc $\D$. For a holomorphic function $f$ the supremum of
\[
 D(|f|^2)(z)=(1-|z|^2)^2|f'(z)|^2
\]
is the square of the Bloch seminorm. A second application of $D$ introduces cancellation. Already at the origin we have
\begin{equation}\label{eq:disc0}
 D^2(|f|^2)(0)=|f''(0)|^2-2|f'(0)|^2 .
\end{equation}
The right side may vanish for arbitrarily large $|f'(0)|$. Can this cancellation persist on a whole neighborhood?

In \cite[Section~11, question~(4)]{E06}, \Eng{} asked how the theory of invariant differential tests on bounded symmetric domains changes when the test is allowed to take negative values. His specific example asks whether, for $\nu>1$, finiteness of
\begin{equation}\label{eq:question}
 \sup_{\phi\in\Aut(\D)}
 \int_{\D}\left|D^2(|f\circ\phi|^2)(z)\right|
                    (1-|z|^2)^{\nu-2}\,dA(z)
\end{equation}
characterizes the Bloch space. Here $D^2$ denotes composition and $dA$ is Lebesgue area. The supremum agrees with the one over the standard involutions in the original question, as explained in Section~\ref{sec:prelim}.

For positive tests the polynomial components of the translates of $f$ contribute separately to a sum of squares \cite{AE}. For instance, on the disc, transporting $|f''(0)|^2$ to each point gives a positive test. Its relation to \eqref{eq:disc0} and the higher-order estimates of \cite[Theorem~8 and Proposition~27]{E19} give an upper bound for \eqref{eq:question}. Related positive integral expressions occur in the derivative characterizations of $F(p,q,s)$ spaces \cite[Theorem~3.13]{Zhao} and in isometries for weighted composition operators \cite[Theorem~1.1]{STY}. The difficulty in the reverse estimate here is that the absolute value is taken after subtraction.

Our starting point is a local uniqueness question for $P(D)(|f|^2)=0$. For the disc question, the value and two derivatives of a single expression suffice to rule out local cancellation. In higher dimensions polarization gives a linear system for a finite list of derivatives. This permits continuation of a null solution across a patch of the sphere. The first boundary term then singles out the exceptional polynomials. For those polynomials we study mixed products of a family of rational functions and use Baire's theorem to test additivity. On a general bounded symmetric domain the mixed products serve a second purpose. Pairing with bounded holomorphic functions detects the individual polynomial components even when the diagonal test admits cancellation.

\section{Preliminaries and the classification on the ball} \label{sec:prelim}

Let $\B_d$ be the unit ball in $\C^d$, with $\B_1=\D$. Set $h(z)=1-\norm{z}^2$ and $d\mu(z)=h(z)^{-d-1}dV(z)$, where $dV$ is Lebesgue measure. We use the Hermitian product linear in the first variable. If $\phi_a$ denotes the involutive ball automorphism interchanging $0$ and $a$, then
\begin{equation}\label{eq:ballh}
 h(\phi_a z)=\frac{h(a)h(z)}{|1-\ip{z}{a}|^2}.
\end{equation}
Every automorphism is a product of such a map with a unitary map. We use the normalization
\begin{equation}\label{eq:D}
 D=h\sum_{i,j=1}^d(\delta_{ij}-z_i\bar z_j)\dd_i\db_j,\qquad
 R=\sum_{i=1}^d z_i\dd_i .
\end{equation}
Indeed, the complex Hessian of $-\log h$ defines an invariant metric by \eqref{eq:ballh}. Contraction of the complex Hessian of a function with the inverse metric gives $D$, and its volume measure is a constant multiple of $\mu$. In particular, for $f\in\Hol(\B_d)$,
\[
 E_f=D(|f|^2)=h\left(\sum_i|\dd_i f|^2-|Rf|^2\right)\ge0.
\]
The Bloch space consists of the functions with $\sup E_f<\infty$.

All differential operators below are complex linear with smooth coefficients and have finite order. Invariance means commutation with pullback by the indicated automorphisms. On the ball such an invariant operator is a polynomial in $D$. We record a way to recover that polynomial from tests on holomorphic squares alone. If the order of $L$ is at most $2N+1$, consider its symbol at zero in the form
\[
 S_L(a)=L\big(|\exp(\textstyle\sum_j a_j z_j)|^2\big)(0),
 \qquad a\in\C^d .
\]
It is a polynomial in the real and imaginary parts of $a$. Unitary invariance and transitivity on spheres give $S_L(a)=R_L(\norm a^2)$ with $\deg R_L\le N$, since the restriction to a real coordinate axis is even. The symbol of $D^k$ has leading term $\norm a^{2k}$, by the principal part of \eqref{eq:D} at zero. Hence the $N+1$ samples $a=je_1$, $0\le j\le N$, determine a unique linear combination of $\Id,D,\ldots,D^N$ with the same symbol. Comparing the coefficients of $a^\alpha\bar a^\gamma$ shows agreement on every monomial $z^\alpha\bar z^\gamma$ at zero. Real Taylor polynomials give agreement on smooth germs there, and transitivity gives agreement everywhere.

For $f\in\Hol(\B_d)$ and an invariant operator $L$ put
\begin{align}
 A_L(f)&=L(|f|^2),\qquad b_L(f)=\sup_{x\in\B_d}|A_L(f)(x)|,
 \label{eq:bl}\\
 q_{\nu,L}(f)&=\sup_{\phi\in\Aut(\B_d)}
       \int_{\B_d}|A_L(f\circ\phi)(x)|h(x)^\nu\dmu(x).
 \label{eq:q}
\end{align}
Write $\Bl_L$ and $Q_{\nu,L}$ for their respective finiteness classes. The exponent $\nu$ is real. All comparisons $\asymp$ hold for extended nonnegative quantities with constants independent of $f$. The identity operator is denoted by $\Id$. Changing variables and replacing $\phi$ by its inverse gives
\begin{equation}\label{eq:change}
 q_{\nu,L}(f)=\sup_{\psi\in\Aut(\B_d)}
 \int_{\B_d}|A_L(f)(y)|h(\psi y)^\nu\dmu(y).
\end{equation}
By unitary invariance one can equivalently take the supremum in \eqref{eq:q} over $\phi_a$ alone. Indeed any $\phi$ with $\phi(0)=a$ factors as $\phi_a\circ U$ with $U$ unitary.

\begin{theorem}\label{thm:ball}
Let $P$ be a nonzero polynomial with complex coefficients, $L=P(D)$ and
\[
 \sigma_d=\begin{cases}2&d=1,\\1-d&d\ge2.\end{cases}
\]
For each $\nu\in\R$ the following alternatives hold. The constants in the pointwise comparisons are independent of $\nu$.
\begin{enumerate}
\item If $P(0)\ne0$, then $b_L\asymp b_{\Id}$ and $q_{\nu,L}\asymp q_{\nu,\Id}$.
\item If $P(0)=0$ and $P(\sigma_d)\ne0$, then $b_L\asymp b_D$ and $q_{\nu,L}\asymp q_{\nu,D}$.
\item If $P(0)=P(\sigma_d)=0$, neither $\Bl_L$ nor $Q_{\nu,L}$ is closed under addition.
\end{enumerate}
\end{theorem}

For the zero polynomial both quantities vanish identically. We call the third case of Theorem~\ref{thm:ball} the resonant case. The values $\sigma_d$ depend on the normalization in \eqref{eq:D}. The disc value corresponds to the first positive exceptional value for $4D$ in \cite[Theorem~2.1]{HMR}. In dimension $d>1$, $1-d$ occurs in the family $j(j-d)$ of Le and Tikaradze \cite[Corollary~3.2]{LT} for integrable finite-rank eigenfunctions. Our local uniqueness argument requires neither global integrability nor an eigenfunction assumption on $|f|^2$.

We use a local comparison principle throughout. For $0<r<1$ let $U=r\B_d$ and $U_x=\phi_x U$. Then $y\in U_x$ if and only if $x\in U_y$, by \eqref{eq:ballh}. Also $\mu(U_x)=\mu(U)$ and $h(y)\asymp_r h(x)$ on $U_x$, as seen by writing $y=\phi_x z$ with $z\in U$.

\begin{lemma}\label{lem:transfer}
Let $U=r\B_d$ with $0<r<1$. Suppose that $L,T$ are invariant and
\[
 |A_L(f)(0)|\le C\int_U |A_T(f)|\dmu
\]
for all holomorphic $f$. Then $b_L\lesssim b_T$ and $q_{\nu,L}\lesssim_{\nu}q_{\nu,T}$ for each real $\nu$.
\end{lemma}
\begin{proof}
Applying the hypothesis to $f\circ\phi_x$ bounds $|A_L(f)(x)|$ by $C\int_{U_x}|A_T(f)|\dmu$. Taking the supremum proves the first claim. Multiplication by $h(x)^\nu$, integration and Tonelli's theorem give
\[
 \int_{\B_d}|A_L(f)|h^\nu\dmu
 \le C_{r,\nu}\int_{\B_d}|A_T(f)(y)|h(y)^\nu\mu(U_y)\dmu(y).
\]
Apply this inequality to each $f\circ\phi$.
\end{proof}

For $T=\Id,D$, interior submean estimates give $A_T(f)(0)\lesssim\int_U A_T(f)\dmu$. For $D$ use $E_f\ge h^2\sum_i|\dd_i f|^2$. Hence $b_T\lesssim q_{\nu,T}$ for every $\nu$. If $\nu>d$, the weight has finite mass, so $q_{\nu,T}\asymp b_T$. In particular $Q_{\nu,\Id}=H^\infty$ and $Q_{\nu,D}$ is the Bloch space for these exponents.

\section{The disc and the square of the invariant Laplacian} \label{sec:disc}

\begin{theorem}\label{thm:disc}
On $\D$, $q_{\nu,D^2}\asymp q_{\nu,D}$ for every real $\nu$. For $\nu>1$ the quantity in \eqref{eq:question} is comparable to $\sup_{z\in\D}(1-|z|^2)^2|f'(z)|^2$.
\end{theorem}

\begin{proof}
For holomorphic $u$ on $\D$ write $h=1-|z|^2$ and
\[
 J_u=\dd_z\dd_{\bar z}(h^2|u|^2)
     =|hu'-2\bar z u|^2-2|u|^2 .
\]
First suppose $J_u$ vanishes near zero. Write $a=u(0)$, $b=u'(0)$ and $c=u''(0)$. Comparing the coefficients of $1,\bar z,z\bar z$ gives
\[
 |b|^2=2|a|^2,\qquad b\bar c=4a\bar b,\qquad
 |c|^2-8|b|^2+4|a|^2=0.
\]
If $a\ne0$, the first two equations give $|c|^2=16|a|^2$ and the third gives $|c|^2=12|a|^2$. Thus $u(0)=0$.

We claim that for every $0<r<1$,
\begin{equation}\label{eq:disklocal}
 |u(0)|^2\le C_r\int_{|z|<r}|J_u(z)|\,dA(z).
\end{equation}
Otherwise there are functions $u$ with $|u(0)|=1$ along a sequence for which the integrals tend to zero. To obtain a normal family, fix $0<\rho<\min(r,1/2)$ and put $M=\max_{|z|\le\rho}(\rho-|z|)|u(z)|$. For $|z|<\rho$, let $s=\rho-|z|$. On the disc of center $z$ and radius $s/2$ we have $|u|\le2M/s$. Since $h\ge3/4$ there, the formula for $J_u$ gives $|u'|^2\le C(|J_u|+|u|^2)$ with an absolute constant. Once the integral in \eqref{eq:disklocal} is at most one, the area mean inequality for $|u'|^2$ gives
\[
 |u'(z)|\le C(1+M)/s .
\]
Integration along the radius yields $|u(z)|\le1+C(1+M)\log(\rho/s)$. Multiplying by $s$ gives $M\le\rho+C\rho(1+M)/e$. Choose $\rho$ small enough to absorb the last multiple of $M$. The sequence is now uniformly bounded on $|z|\le\rho/2$. A locally uniform limit along a subsequence satisfies $|u(0)|=1$ and $J_u=0$ there, since the derivatives converge on compact subsets. This contradicts the first part.

Take $u=f'$. Then $E_f=h^2|u|^2$ and $|A_{D^2}(f)|\dmu=|J_u|\,dA$. Inequality \eqref{eq:disklocal} is the required reverse estimate at zero. Conversely, \eqref{eq:disc0} and the interior estimates for $u,u'$ give $|A_{D^2}(f)(0)|\lesssim_r\int_{|z|<r}E_f\dmu$. Lemma~\ref{lem:transfer} and the comparison following it prove both assertions.
\end{proof}

\section{Local null solutions and comparison estimates} \label{sec:rigid}

The main step in the first two cases of Theorem~\ref{thm:ball} is to rule out nonconstant local null solutions. We first explain why an identity on an arbitrarily small ball can be tested at the boundary of the unit ball.

\begin{lemma}\label{lem:continue}
Let $P$ have degree $N\ge1$ and leading coefficient $p_N$. If $f$ is a holomorphic germ at zero and $P(D)(|f|^2)=0$ there, then $f$ extends holomorphically to a connected open set in $\C^d$ containing zero and a relatively open nonempty patch of the unit sphere. The differential identity holds throughout this set, with $D$ given by \eqref{eq:D}.
\end{lemma}
\begin{proof}
The coefficients of $D$ are polynomials in $z,\bar z$. Expansion of the identity gives
\begin{equation}\label{eq:poly}
 0=\sum_{|\alpha|,|\gamma|\le N}
 c_{\alpha\gamma}(z,\bar z)
 \dd^\alpha f(z)\overline{\dd^\gamma f(z)}.
\end{equation}
Choose a finite set $A$ of multi-indices containing zero and all exponents of $z$ and $\bar z$ in these coefficients. Define
\[
 W(z)=(z^\eta\dd^\alpha f(z))_{\eta\in A,\ |\alpha|\le N},
 \qquad M(z)v=(z^\eta v_\alpha)_{\eta\in A,\ |\alpha|\le N}.
\]
There is a constant matrix $J$ such that the right hand side of \eqref{eq:poly} is $W(z)^*JW(z)$. Use the same coefficient expansion for arbitrary formal derivative data $v$ in place of the derivatives of $f$. The matrix $J$ may be non-Hermitian.

Polarization gives $W(y)^*JW(x)=0$ for all sufficiently small $x,y$. Indeed, all coefficients in the convergent power series in $z,\bar z$ on the diagonal vanish. Thus the span $S$ of the local values of $W$ satisfies $u^*Jv=0$ for all $u,v\in S$. Fix a constant matrix $T$ with $\ker T=S$. Then
\begin{equation}\label{eq:linearsys}
 TM(z)(\dd^\alpha f(z))_{|\alpha|\le N}=0 .
\end{equation}
The columns of $TM(0)$ corresponding to order $N$ are independent. Indeed, suppose $TM(0)v=0$ and all components of $v$ below order $N$ vanish. The only terms of bidegree $(N,N)$ in derivatives come from the principal part of $p_ND^N$. At zero this gives
\[
 0=(M(0)v)^*J(M(0)v)
    =p_N\sum_{|\alpha|=N}\frac{N!}{\alpha!}|v_\alpha|^2.
\]
Since $p_N\ne0$, this forces $v=0$.

Select rows giving an invertible square minor on these columns at zero and call its determinant $p(z)$. This is a holomorphic polynomial with $p(0)\ne0$. Solving the selected equations in \eqref{eq:linearsys} expresses every derivative of order $N$ as a rational linear combination of lower derivatives, with denominator $p$. In particular $Y=(\dd^\alpha f)_{|\alpha|<N}$ satisfies $\dd_iY=A_i(z)Y$ near zero, with rational matrices $A_i$ holomorphic wherever $p\ne0$.

Consider the open star-shaped set
\[
 V=\{x\in\C^d:p(tx)\ne0\text{ for all }0\le t\le1\}.
\]
Openness follows by compactness of the segment. Given any unit vector $u$, the polynomial $\zeta\mapsto p(\zeta u)$ has only finitely many roots. One can choose a phase $\theta$ so that the segment from zero to $e^{i\theta}u$ misses them. Thus $V$ meets the sphere in a nonempty open patch. For $x\in V$ solve
\[
 Z'(t)=\sum_i x_iA_i(tx)Z(t),\qquad Z(0)=Y(0),\quad 0\le t\le1.
\]
Successive approximations of the integral equation converge uniformly for $x$ on compact subsets of $V$. Indeed, if the coefficient matrix along the segments is bounded by $B$, the $n$th iterated integral is bounded by $B^n\norm{Y(0)}/n!$. Hence $Z(1)$ is holomorphic in $x$, and equals $Y(x)$ near zero by uniqueness. Its first component extends $f$. Real analytic continuation on $V$ proves the identity for this extension. Only the solutions along radial segments enter this argument.
\end{proof}

\begin{lemma}\label{lem:rigidity}
If a holomorphic germ $f$ at zero satisfies $P(D)(|f|^2)=0$, then $f=0$ when $P(0)\ne0$, and $f$ is constant when $P(0)=0$ and $P(\sigma_d)\ne0$.
\end{lemma}
\begin{proof}
A nonzero constant polynomial presents no difficulty. Otherwise apply Lemma~\ref{lem:continue}. For an integer $j\ge0$ and $U$ smooth near the resulting patch,
\begin{equation}\label{eq:boundary}
 D(h^jU)=j(j-d)h^jU+h^{j+1}U_1
\end{equation}
for a smooth $U_1$. In fact $Dh^j=j(j-d)h^j-j^2h^{j+1}$, and the mixed terms contain an extra factor $h$ since $\sum_i(\delta_{ij}-z_i\bar z_j)\bar z_i=h\bar z_j$. Iteration replaces $j(j-d)$ in the leading term of \eqref{eq:boundary} by $P(j(j-d))$ for $P(D)$. If $P(0)\ne0$, take $j=0$ and restrict to the sphere. Then $f$ vanishes on the patch and hence identically.

Now let $P(X)=XQ(X)$. We have $Q(D)E_f=0$. For $d=1$, $E_f=h^2|f'|^2$ and \eqref{eq:boundary} gives $Q(2)|f'|^2=0$ on the arc. For $d>1$ the coefficient of $h$ gives, on the sphere,
\[
 Q(1-d)\left(\sum_i|\dd_i f|^2-|Rf|^2\right)=0.
\]
In each case $Q(\sigma_d)\ne0$. On the disc, uniqueness for $f'$ across the arc gives constancy. On the sphere in higher dimensions the expression in parentheses is the squared norm of the complex tangential differential of $f$. Equality in Cauchy--Schwarz gives $\dd_i f(z)=\bar z_i Rf(z)$ there. For each unit vector $u$ in the patch the holomorphic functions
\[
 \bar u_j\dd_i f(\zeta u)-\bar u_i\dd_j f(\zeta u)
\]
vanish on an arc about $\zeta=1$. The radial construction in Lemma~\ref{lem:continue} continues this identity along the segment towards zero. It follows that $\bar z_j\dd_i f(z)-\bar z_i\dd_j f(z)=0$ on an open cone inside the ball. For $j\ne i$, differentiation in $\bar z_j$ gives $\dd_i f=0$ there. Uniqueness proves constancy.
\end{proof}

\begin{proposition}\label{prop:coercive}
In cases (1) and (2) of Theorem~\ref{thm:ball} let $N=\deg P$ and $U=\frac12\B_d$. Set $g=f$ in case (1) and $g=f-f(0)$ in case (2). For all $f\in\Hol(\B_d)$,
\begin{equation}\label{eq:coercive}
 \sum_{|\alpha|\le N}\int_U|\dd^\alpha g|^2\dV
 \le C\int_U |A_L(f)|\dV .
\end{equation}
\end{proposition}
\begin{proof}
If $P(0)=0$, then $A_L(g)=A_L(f)$ because $D$ kills holomorphic and antiholomorphic functions. The assertion for $N=0$ is immediate. For $N\ge1$, choose a phase $\eta$ so that $\eta p_N>0$. Here $p_N$ is the leading coefficient of $P$. On $\overline U$ the coefficient matrix of $D$ is uniformly positive definite. Its $N$-fold tensor power is uniformly positive on symmetric tensors of order $N$. This gives the leading form in $\eta A_L(g)$ on derivatives of order $N$. Every other term contains a derivative of order less than $N$ in at least one factor. Young's inequality, with a sufficiently small coefficient on the derivatives of order $N$, gives
\begin{equation}\label{eq:garding}
 \operatorname{Re}(\eta A_L(g))
 \ge c\sum_{|\alpha|=N}|\dd^\alpha g|^2
     -C\sum_{|\alpha|<N}|\dd^\alpha g|^2
 \quad\text{on } U.
\end{equation}

Suppose \eqref{eq:coercive} fails. Choose a sequence $g_n$ with left side one and $\int_U|A_L(g_n)|\dV\to0$. Interior estimates give a subsequence converging with all derivatives on compact subsets of $U$ to a holomorphic $g_0$. Then $A_L(g_0)=0$ on $U$ and, in case (2), $g_0(0)=0$. Lemma~\ref{lem:rigidity} gives $g_0\equiv0$.

To control the lower derivatives up to the boundary of $U$, fix $1/2\le s<1$ and let $v=\dd^\alpha g_n$, $|\alpha|<N$. Then
\[
 \int_U |v(z)-v(sz)|^2\dV(z)
 \le C_d(1-s)\int_s^1\int_U\sum_i|\dd_i v(tz)|^2\dV(z)\,dt
 \le C_d'(1-s)^2 .
\]
The first inequality follows by integration on the segment and Cauchy--Schwarz. The second uses $t^{-2d}\le2^{2d}$ and the normalization. For fixed $s$ the integral of $|v(sz)|^2$ tends to zero. Letting $s\uparrow1$ shows that every lower derivative tends to zero in $L^2(U)$. Integrating \eqref{eq:garding} forces the same conclusion for the top derivatives, contradicting the normalization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ball}, cases (1) and (2)]
Let $T=\Id$ or $D$, respectively. By interior estimates, $A_T(f)(0)$ is bounded by a constant times the left side of \eqref{eq:coercive}. Conversely the finitely many derivatives of $g$ occurring at zero have squared moduli bounded by $C\int_U A_T(f)\dmu$. For $T=D$ use $g(0)=0$ and $E_f\gtrsim\sum_i|\dd_i f|^2$ on $U$. Expanding $A_L(g)(0)$ therefore proves the reverse local inequality. The two volume measures are comparable on $U$, so Lemma~\ref{lem:transfer} applies in both directions.
\end{proof}

\begin{remark}
For $\nu\le d$ one has $Q_{\nu,\Id}=\{0\}$ by the monotonicity of spherical means of $|f|^2$. For $d>1$ and $\nu\le d-1$, $Q_{\nu,D}$ consists only of constants. Indeed, after moving a point with nonzero differential to zero, the linear term of $f$ contributes $(1-r^2)(1-r^2/d)\sum_i|\dd_i f(0)|^2$ to the normalized spherical mean of $E_f$ at radius $r$. Distinct degrees are orthogonal under scalar rotations and every degree contributes nonnegatively. The radial integral diverges in the indicated range.
\end{remark}

\section{Failure of additivity on the ball}\label{sec:resonance}

Throughout this section $P\ne0$, $P(0)=P(\sigma_d)=0$ and $L=P(D)$. The obstruction to additivity comes from mixed products. We first identify a null function and then show that its mixed products cannot satisfy the bounds that additivity would imply.

\begin{lemma}\label{lem:pole}
The function
\[
 f(z)=
 \begin{cases}
 (1+z)/(1-z)&d=1,\\
 z_2/(1-z_1)&d\ge2
 \end{cases}
\]
satisfies $A_L(f)=0$ and has unbounded $E_f$.
\end{lemma}
\begin{proof}
Put $K=h/|1-z_1|^2$. Direct differentiation gives $E_f=4K^2$ on the disc and $E_f=K$ in higher dimensions. In the latter case $\dd_1 f=Rf=z_2/(1-z_1)^2$. For $m=1,2$, the identity
\[
 D h^m=m(m-d)h^m-m^2h^{m+1}
\]
gives $DK^m=m(m-d)K^m$. Indeed, compose with $\phi_{te_1}$, divide by $h(te_1)^m$ and let $t\uparrow1$. By \eqref{eq:ballh} the normalized $m$th power converges locally smoothly to $K^m$, and the normalized $(m+1)$st power tends to zero. Thus $DE_f=\sigma_d E_f$. Writing $P(X)=XQ(X)$ gives $A_L(f)=Q(\sigma_d)E_f=0$. Finally $K(te_1)=(1+t)/(1-t)$.
\end{proof}

Related pole factors occur in invariant harmonic products \cite{AR,LT}. To study their interaction, set
\[
 B_L(f,u)=L(f\bar u),\qquad
 M_\lambda(f,u)=\sup_{\phi\in\Aut(\B_d)}
    \int_{\B_d}|B_L(f,u)(\phi z)|\,d\lambda(z).
\]
Here $\lambda$ is a nonzero positive Borel measure on $\B_d$ that is a countable sum of finite measures. This includes all $\sigma$-finite measures. Write $M=M_\lambda$ and $\mathcal X_{\lambda,L}=\{f\in\Hol(\B_d):M(f,f)<\infty\}$. For the point mass at zero and for $h^\nu d\mu$ the diagonal quantity is $b_L$ and $q_{\nu,L}$, respectively.

Simultaneous precomposition by an automorphism leaves $M$ unchanged. Since $P(0)=0$, adding a constant in either slot also leaves it unchanged. Moreover, $M(f,u)=0$ implies $B_L(f,u)\equiv0$. Indeed, a point of the support of $\lambda$ can be moved to any point where the continuous density is nonzero. Such a support point exists by second countability. We will use the identity
\begin{equation}\label{eq:polar}
 4B_L(f,u)=\sum_{\ell=0}^3 i^\ell A_L(f+i^\ell u).
\end{equation}
In particular, if $\mathcal X_{\lambda,L}$ is additive, then $M(f,u)<\infty$ for all its members $f,u$. This uses only sesquilinearity, even for complex coefficients.

For $|a|\le1$ and $-1<s<1$ define
\begin{equation}\label{eq:probes}
 p_a(z)=\frac{z_j}{1-a z_1},\qquad
 g_s=(1-s^2)^{\kappa/2}p_s,\qquad
 (j,\kappa)=
 \begin{cases}(1,2)&d=1,\\(2,1)&d>1.\end{cases}
\end{equation}
By Lemma~\ref{lem:pole}, $A_L(p_1)=0$. On the disc the pole in that lemma is $1+2p_1$. Scalar rotations give $A_L(p_a)=0$ whenever $|a|=1$.

\begin{lemma}\label{lem:probes}
For every measure $\lambda$ as above,
\begin{align}
 \sup_{-1<s,t<1} M(g_s,g_t)&\le M(p_0,p_1),\label{eq:upperprobe}\\
 M(p_1,g_s)&=\left(\frac{1+s}{1-s}\right)^{\kappa/2} M(p_1,p_0),
       \qquad M(p_1,p_0)>0. \label{eq:lowerprobe}
\end{align}
If $\mathcal X_{\lambda,L}$ is additive, then $M(p_0,p_1)<\infty$.
\end{lemma}

\begin{proof}
We keep the two orders of the arguments distinct. For $|a|<1$ we have
\begin{equation}\label{eq:poisson}
 M(p_0,p_a)\le M(p_0,p_1).
\end{equation}
For fixed $w\in\B_d$, $a\mapsto B_L(p_0,p_a)(w)$ is antiholomorphic on a neighborhood of the closed disc. Its modulus is bounded by the Poisson integral of its boundary values in modulus. Put $w=\phi z$, integrate in $z$ and use Tonelli's theorem. For $|\zeta|=1$, precomposition by $z\mapsto\zeta z$ takes $(p_0,p_1)$ to $(\zeta p_0,\zeta p_\zeta)$, so all the boundary bounds are $M(p_0,p_1)$. Taking the supremum in $\phi$ gives \eqref{eq:poisson}.

For real $|s|<1$ consider the automorphism
\[
 \Phi_s(z)=\left(\frac{z_1+s}{1+sz_1},
              \frac{\sqrt{1-s^2}\,z'}{1+sz_1}\right).
\]
The second coordinate block is absent when $d=1$. Denote equality up to an additive constant by $\equiv_c$. Substitution gives
\begin{equation}\label{eq:axial}
 g_t\circ\Phi_s\equiv_c g_{(t-s)/(1-st)},\qquad
 p_1\circ\Phi_s\equiv_c
       \left(\frac{1+s}{1-s}\right)^{\kappa/2}p_1 .
\end{equation}
Here $1-((t-s)/(1-st))^2=(1-s^2)(1-t^2)/(1-st)^2$. In particular $g_s\circ\Phi_s\equiv_c p_0$ and $\norm{g_s}_\infty\le2$, since $g_s(0)=0$ and $\norm{p_0}_\infty=1$. With $b=(t-s)/(1-st)$, simultaneous precomposition gives
\[
 M(g_s,g_t)=M(p_0,g_b)=(1-b^2)^{\kappa/2}M(p_0,p_b)
 \le M(p_0,p_1).
\]
The same change of variables for $(p_1,g_s)$ proves the equality in \eqref{eq:lowerprobe}.

To see strict positivity, suppose $M(p_1,p_0)=0$. We would have $B_L(p_1,p_s)(0)=0$ for every $-1<s<1$ by \eqref{eq:lowerprobe} and the support argument. Let $N=\deg P$ and let $c_N$ denote its leading coefficient. At the origin only terms of equal holomorphic and antiholomorphic degree can pair, by scalar rotation invariance. The degree $k$ part of $p_s$ is $s^{k-1}z_1^{k-1}z_j$ for $k\ge1$. Hence $B_L(p_1,p_s)(0)$ is a polynomial in the real variable $s$ with coefficient of $s^{N-1}$ equal to
\[
 c_N\sum_{|\alpha|=N}\frac{N!}{\alpha!}
       \big|\dd^\alpha(z_1^{N-1}z_j)(0)\big|^2\ne0 .
\]
Here we used the principal form at zero from Lemma~\ref{lem:continue}. This is a contradiction.

Finally suppose $\mathcal X_{\lambda,L}$ is additive. For fixed $w$, the expression
\[
 (1-a w_1)^{N+1}B_L(p_a,p_1)(w)
\]
is a polynomial in $a$ of degree at most $N+1$. Indeed, an order $k$ derivative of $p_a$ has denominator $(1-a w_1)^{k+1}$ and numerator of degree at most $k$ in $a$. Interpolate at $N+2$ distinct points $\zeta_\ell$ on the unit circle and evaluate at zero. Since $|1-\zeta_\ell w_1|\le2$, the interpolation constants give
\[
 M(p_0,p_1)\le C_N\sum_{\ell=1}^{N+2}M(p_{\zeta_\ell},p_1)<\infty .
\]
The last inequality follows from \eqref{eq:polar} and the null identities. In particular, no finiteness assumption on the measure or on the diagonal test of $p_0$ was used.
\end{proof}

\begin{theorem}\label{thm:resonance}
If $P\ne0$ and $P(0)=P(\sigma_d)=0$, then $\mathcal X_{\lambda,P(D)}$ is not closed under addition for any nonzero positive Borel measure $\lambda$ on $\B_d$ that is a countable sum of finite measures.
\end{theorem}

\begin{proof}
Assume additivity. Lemma~\ref{lem:probes} gives a common finite bound $K$ for $M(g_s,g_t)$, whereas $M(p_1,g_s)$ is unbounded. We show why these two facts are incompatible.

Choose $s_n\in(-1,1)$ with $M(p_1,g_{s_n})>n2^n$, $n\ge1$. For $a=(a_n)\in\ell^\infty$ put
\[
 F_a=\sum_{n\ge1}2^{-n}a_n g_{s_n}.
\]
The series converges uniformly on the ball, and all derivatives converge locally uniformly. For the partial sums, expanding both slots gives a diagonal bound $K\norm{a}_\infty^2$. Fatou's lemma for each automorphism preserves this bound in the limit. Thus $F_a\in\mathcal X_{\lambda,L}$, and \eqref{eq:polar} gives $T(a):=M(p_1,F_a)<\infty$ for every $a$.

The seminorm $T$ is lower semicontinuous. Indeed, convergence in $\ell^\infty$ gives local uniform convergence of all derivatives of $F_a$, so we can again apply Fatou's lemma before taking the supremum. The closed sets $\{T\le m\}$, $m\in\mathbb N$, cover $\ell^\infty$. By Baire's theorem one contains a ball. Subtracting its center and using homogeneity gives $T(a)\le C\norm{a}_\infty$. But for the $n$th unit vector,
\[
 T(e_n)=2^{-n}M(p_1,g_{s_n})>n .
\]
This contradiction proves the theorem.
\end{proof}

Taking $\lambda=\delta_0$ and $\lambda=h^\nu d\mu$ proves case~(3) of Theorem~\ref{thm:ball}. The measure may have infinite mass, and the witnesses may depend on it. In particular, $D^2$ gives the first-order test in every dimension, while $D^2-\sigma_d D$ fails additivity for every exponent.

\section{Additivity on bounded symmetric domains}\label{sec:general}

Let $\Omega\subset\C^d$ be an irreducible bounded symmetric domain in its standard circular realization. Put $G=\Aut(\Omega)^0$ and let $K$ be the stabilizer of zero in $G$. Use a $K$-invariant Hermitian inner product on the ambient space. Let $h(z)=h(z,z)$ be the generic norm with $h(0)=1$, and let $p$ be the genus. We use $d\mu=h^{-p}dV$ and definitions \eqref{eq:bl}--\eqref{eq:q} with $\Omega,G$ in place of $\B_d,\Aut(\B_d)$. The polarized generic norm will be denoted by $h(x,y)$. Recall that $\int_\Omega h^\nu\dmu<\infty$ exactly when $\nu>p-1$ \cite{FK,AE}.

The holomorphic polynomials split into pairwise inequivalent irreducible $K$-modules $\mathcal P_m$, indexed by signatures $m_1\ge\cdots\ge m_{\operatorname{rank}\Omega}\ge0$ of integers \cite{FK,AE}. Write $\pi_m f$ for the projection of the homogeneous Taylor term of degree $|m|=\sum m_i$ at zero onto $\mathcal P_m$. We use the Fischer inner product, linear in the first variable, with orthogonal monomials of squared norm $\alpha!$ in orthonormal coordinates. For $a\in G$ with $a(0)=x$, put
\[
 \Delta_m(f\bar u)(x)
 =\ip{\pi_m(f\circ a)}{\pi_m(u\circ a)}_F .
\]
The right side is independent of the choice of $a$ by unitarity. In particular each component is covariant under $G$. For a finite-order invariant operator $L$ write
\begin{equation}\label{eq:components}
 L=\sum_{m\in I}c_m\Delta_m,\qquad
 L_+=\sum_{m\in I}|c_m|\Delta_m ,
\end{equation}
where $I$ is finite and all $c_m$ in the sum are nonzero. The empty sum is allowed.

For completeness, $B_L(f,u)(0)=L(f\bar u)(0)$ is a $K$-invariant sesquilinear form on finite Taylor data. Schur's lemma makes the off-diagonal blocks zero and each diagonal block a unique scalar multiple of the Fischer inner product. Transitivity gives \eqref{eq:components} at all points. These product identities determine the operators on smooth functions. At a given point a real Taylor polynomial through the required order has the same jet as the input and is a finite sum of holomorphic times antiholomorphic polynomials. In particular, invariance on these products suffices for the argument.

We give the criterion for a general finite measure. For a positive Borel measure $\lambda$ on $\Omega$ use
\[
 M_\lambda(f,u)=\sup_{a\in G}\int_\Omega
  |B_L(f\circ a,u\circ a)(x)|\,d\lambda(x),\qquad
 \mathcal X_{\lambda,L}=\{f\in\Hol(\Omega):M_\lambda(f,f)<\infty\}.
\]
We suppress $L$ in $M_\lambda$ when it is fixed. At a point $x=a(0)$ the positive test is $\sum_{m\in I}|c_m|\norm{\pi_m(f\circ a)}_F^2$. Thus
\begin{equation}\label{eq:active}
 f\in\Bl_{L_+}\quad\Longleftrightarrow\quad
 \sup_{a\in G}\norm{\pi_m(f\circ a)}_F<\infty
 \quad\text{for every }m\in I .
\end{equation}

\begin{theorem}\label{thm:general}
Let $L$ be as in \eqref{eq:components}, and let $\lambda$ be any nonzero finite positive Borel measure on $\Omega$. Then $\mathcal X_{\lambda,L_+}=\Bl_{L_+}$. The following conditions are equivalent.
\begin{enumerate}
\item $\mathcal X_{\lambda,L}$ is closed under addition.
\item $f+u\in\mathcal X_{\lambda,L}$ whenever $f\in\mathcal X_{\lambda,L}$ and $u\in H^\infty(\Omega)$.
\item $\mathcal X_{\lambda,L}=\Bl_{L_+}$.
\end{enumerate}
More precisely, for each $f\in\Hol(\Omega)$,
\begin{equation}\label{eq:recover}
 f\in\Bl_{L_+}\quad\Longleftrightarrow\quad
 M_\lambda(f,u)<\infty\quad\text{for every }u\in H^\infty(\Omega).
\end{equation}
\end{theorem}

\begin{proof}
We may suppose that zero belongs to the support of $\lambda$. Indeed, move a support point to zero by an element $b\in G$ and replace $\lambda$ by its pushforward under $b$. Covariance and the substitution $a\mapsto a\circ b$ leave every mixed supremum unchanged.

Cauchy estimates at zero give
\[
 \sup_{a\in G}\norm{\pi_m(u\circ a)}_F
 \le C_m\norm{u}_\infty,\qquad u\in H^\infty(\Omega).
\]
Together with \eqref{eq:active} and finiteness of $\lambda$ this proves the forward implication in \eqref{eq:recover}. It also gives
\begin{equation}\label{eq:chain}
 H^\infty(\Omega)\subseteq\Bl_{L_+}
 \subseteq\mathcal X_{\lambda,L_+}\subseteq\mathcal X_{\lambda,L}.
\end{equation}

Suppose the mixed bounds on the right of \eqref{eq:recover} hold. Fix $m\in I$ and a Fischer unit vector $v\in\mathcal P_m$. Since $B_L(v,v)(0)=c_m\ne0$, a sufficiently small compact neighborhood $E$ of zero satisfies
\[
 \ell(v)\ne0,\qquad
 \ell(F)=\int_E B_L(F,v)(x)\,d\lambda(x).
\]
Indeed one may require $|B_L(v,v)-c_m|<|c_m|/2$ on $E$, and $\lambda(E)>0$. The functional $\ell$ is continuous on $\Hol(\Omega)$ with the topology of locally uniform convergence. There is no symmetry requirement on $E$ or $\lambda$.

For $a\in G$ the conjugate-linear functionals
\[
 \Lambda_a(u)=\int_E B_L(f\circ a,u\circ a)(x)\,d\lambda(x)
\]
are continuous on $H^\infty(\Omega)$ by interior estimates. They are pointwise bounded by $M_\lambda(f,u)$. Uniform boundedness gives $\sup_a\norm{\Lambda_a}<\infty$. Substituting $u=v\circ a^{-1}$ gives
\begin{equation}\label{eq:observed}
 \sup_{a\in G}|\ell(f\circ a)|<\infty .
\end{equation}

We explain why this single functional detects the entire $m$th component. For $k\in K$ put $R_kF=F\circ k$. By irreducibility the restrictions of $\ell\circ R_k$ to $\mathcal P_m$ span its dual. Choose finitely many $k_j$ whose restrictions form a basis. With normalized Haar measure $dk$, $d_m=\dim\mathcal P_m$ and $\chi_m$ the character of $k\mapsto R_{k^{-1}}$ on $\mathcal P_m$, Schur orthogonality gives
\[
 \pi_m F=d_m\int_K\overline{\chi_m(k)}R_{k^{-1}}F\,dk .
\]
The formula holds first for polynomials and then for holomorphic functions by locally uniform convergence of the homogeneous Taylor expansion on the balanced domain. Applying $\ell\circ R_{k_j}$ to this formula for $F=f\circ a$ and using \eqref{eq:observed} bounds every dual coordinate of $\pi_m(f\circ a)$ uniformly in $a$. This proves \eqref{eq:active} and completes \eqref{eq:recover}.

Under condition (2), \eqref{eq:polar} gives the mixed bounds for each member of $\mathcal X_{\lambda,L}$. Hence (2) implies (3) by \eqref{eq:chain}. Condition (3) implies (1) by \eqref{eq:active}, and (1) implies (2) by \eqref{eq:chain}. Finally $\mathcal X_{\lambda,L_+}$ is additive by the sum-of-squares formula. Applying the result just proved to $L_+$ gives $\mathcal X_{\lambda,L_+}=\Bl_{L_+}$.
\end{proof}

The same proof works with the full automorphism group in the supremum if $L$ is invariant under that group. Only the connected isotropy group is needed in the projection argument. For the standard weights the two suprema then agree. Indeed, write any automorphism as $a\circ k$ with $a\in G$ and $k$ fixing zero. The latter preserves $h$ and $d\mu$, so it drops out of the integral by covariance and a change of variables.

Taking $\lambda=\delta_0$ and $\lambda=h^\nu d\mu$ gives
\begin{align*}
 \Bl_L\text{ is additive}
   &\quad\Longleftrightarrow\quad \Bl_L=\Bl_{L_+},\\
 Q_{\nu,L}\text{ is additive}
   &\quad\Longleftrightarrow\quad Q_{\nu,L}=Q_{\nu,L_+}=\Bl_{L_+}
   \qquad(\nu>p-1).
\end{align*}
In either case a member outside $\Bl_{L_+}$ loses membership upon addition of some bounded holomorphic function. In fact, \eqref{eq:recover} supplies a mixed test of infinite size, and \eqref{eq:polar} supplies one of four phases of the bounded summand. The integrable-weight restriction enters through the finite mass in \eqref{eq:chain}.

\begin{proposition}\label{prop:tube}
For each $r\ge2$ there is an invariant operator $L$ on the irreducible matrix ball $\Omega_r=\{X\in M_r(\C):I-X^*X>0\}$ and a pair $F_1,F_2\in\Hol(\Omega_r)$ with $A_L(F_i)\equiv0$, such that
\[
 b_L(F_1+F_2)=\infty,\qquad
 M_\lambda(F_1+F_2,F_1+F_2)=\infty
\]
for every nonzero positive Borel measure $\lambda$ on $\Omega_r$. In particular the same pair works for all real weights.
\end{proposition}
\begin{proof}
Consider the tube and its Cayley transform
\[
 \mathcal H_r=\{Z\in M_r(\C):Y=(Z-Z^*)/(2i)>0\},\qquad
 C(Z)=(Z-iI)(Z+iI)^{-1}.
\]
The inverse is $C^{-1}(X)=i(I+X)(I-X)^{-1}$. The identity
\[
 I-C(Z)^*C(Z)=4\big((Z+iI)^{-1}\big)^*Y(Z+iI)^{-1}
\]
proves the forward inclusion. For $X\in\Omega_r$, $I-X$ is invertible since $\norm X_{\rm op}<1$. Substitution of $C^{-1}(X)$ in the same identity gives $Y>0$. Taking determinants gives
\[
 \det(I-C(Z)^*C(Z))=\frac{4^r\det Y}{|\det(Z+iI)|^2}.
\]
Thus the pullback of $-4\log\det(I-X^*X)$ differs from $-4\log\det Y$ by a pluriharmonic function. The resulting invariant metric, proportional to the Bergman metric, is $\tr(Y^{-1}U Y^{-1}V^*)$ on tangent vectors $U,V$. Contracting the complex Hessian with its inverse gives
\[
 D_{\mathcal H}=\sum_{a,b,c,d=1}^r
 Y_{ac}Y_{db}\,\partial_{Z_{ab}}\bar\partial_{Z_{cd}}.
\]
Transport $D_{\mathcal H}(D_{\mathcal H}-\tfrac12\Id)$ by $C$ to obtain $L$ on $\Omega_r$, and take $F_i(X)=(C^{-1}(X))_{ii}$. Writing $f_i(Z)=Z_{ii}$, direct differentiation gives
\[
 D_{\mathcal H}(f_i\bar f_j)=Y_{ij}Y_{ji},\qquad
 D_{\mathcal H}(Y_{ij}Y_{ji})=\tfrac12Y_{ii}Y_{jj}.
\]
Each mixed product term in the second identity contributes $Y_{ii}Y_{jj}/4$. Thus $A_L(F_i)=0$, while
\[
 A_L(F_1+F_2)(C(Z))=Y_{11}Y_{22}-|Y_{12}|^2>0.
\]
Let $H=A_L(F_1+F_2)$. For $t>0$ the automorphisms $a_t=C\circ(t\Id)\circ C^{-1}$ form a continuous path through the identity and satisfy $H\circ a_t=t^2H$. This proves the pointwise assertion. Since $H$ is strictly positive everywhere, $\int H\,d\lambda$ is positive, possibly infinite. The translated integrals $t^2\int H\,d\lambda$ have infinite supremum. In bounded coordinates the weights in particular are $\det(I-X^*X)^{\nu-2r}dV(X)$.
\end{proof}

Together with $D^2-2D$ on the disc this gives examples of nonadditivity in every rank.

\section{The null class in higher rank}\label{sec:null}

The polarization used in Lemma~\ref{lem:continue} also applies to \eqref{eq:components}. The point to establish in higher rank is that the coefficient functions can still be chosen polynomial. We adapt the Peirce decomposition argument for polynomial kernels in \cite[Section~5]{Height} to each individual polynomial input.

\begin{proposition}\label{prop:zero}
Let $L$ be as in \eqref{eq:components} and put $M_*=\max(\{0\}\cup\{|m|:m\in I\})$. There is a fixed finite list of pairs of multi-indices $(\eta,\alpha)$ with $|\alpha|\le M_*$ and a constant complex matrix $J$ such that, for every holomorphic $f$ on $\Omega$,
\[
 W_f(z)=\big(z^\eta\dd^\alpha f(z)\big)_{(\eta,\alpha)},\qquad
 A_L(f)(z)=W_f(z)^*J W_f(z).
\]
In particular
\begin{equation}\label{eq:zero}
 \{f:A_L(f)\equiv0\}=
 \bigcup_S\{f:W_f(z)\in S\text{ for all }z\in\Omega\},
\end{equation}
where $S$ ranges over the subspaces satisfying $u^*Jv=0$ for all $u,v\in S$. Each term of this union is the solution space of a finite system of linear differential equations with polynomial coefficients.
\end{proposition}

\begin{proof}
First let $q$ be a holomorphic polynomial of degree at most $n$. We show that $\Delta_m(|q|^2)$ is a polynomial in $x,\bar x$ of total degree at most $2(|m|+n)$. This is immediate for $m=0$. For $M=|m|>0$ use the involution formula in the Jordan triple realization \cite[Section~2, formula~(15)]{AE},
\[
 \phi_x(z)=x-B(x,x)^{1/2}(I-\mathcal D(z,x))^{-1}z,\qquad
 \mathcal D(z,x)y=\{z,x,y\},
\]
where $B$ is the Bergman operator in the normalization $\{e,e,e\}=e$ for tripotents. The degree $M$ term of $q\circ\phi_x$ uses only $\mathcal D(z,x)^jz$, $0\le j<M$, from the resolvent.

Fix a Jordan frame $e_1,\ldots,e_r$ and write $x=\sum t_j e_j$ with $t_j$ real and $|t_j|<1$. On the joint Peirce space $Z_{il}$ the positive square root acts by $s_i s_l$, where $s_j=\sqrt{1-t_j^2}$ and $s_0=1$. Regard the $s_j$ as independent real variables in the truncated expression. Changing the sign of $s_j$ has the effect of precomposing with $k_j=\exp(2\pi i\mathcal D(e_j,e_j))\in K$. Indeed, $k_j$ fixes $x$, acts on $Z_{il}$ by $(-1)^{\delta_{ij}+\delta_{lj}}$ and intertwines the truncated resolvent at $x$. The equivariance of $\pi_m$ and invariance of the Fischer norm imply that $\norm{\pi_m(q\circ\phi_x)}_F^2$ is even in each $s_j$. A degree $k$ term in $z$ of the truncated map has parameter degree at most $k+1$, including the constant term $x$. A product of at most $n$ such terms contributing to degree $M$ therefore has parameter degree at most $M+n$. Squaring and substituting $s_j^2=1-t_j^2$ gives the asserted bound on the frame.

Every real line through zero admits such a frame by spectral decomposition. Hence the restriction to each line is a polynomial of the same bounded degree on the whole intersection with $\Omega$. Near zero the positive square root is real analytic, as follows by inverting the squaring map at the identity. The Taylor polynomial at zero through degree $2(M+n)$ therefore agrees with the restriction on every line. This proves the global assertion using analyticity only near zero.

Polarization in $q$ gives polynomial values of $L(z^\beta\bar z^\gamma)$. At $x$ put
\[
 T_x f(z)=\sum_{|\alpha|\le M_*}
         \frac{\dd^\alpha f(x)}{\alpha!}(z-x)^\alpha .
\]
Composition with an automorphism taking zero to $x$ preserves agreement of the jets through order $M_*$. Thus for every $m\in I$ the projected homogeneous terms of the two composites agree, so $A_L(f)(x)=A_L(T_xf)(x)$. Expanding the powers of $z-x$ and using the preceding polynomial values gives a sum of products of derivatives with polynomial coefficients in $x,\bar x$. Collecting monomials yields the same list and matrix for all $f$.

Polarization in the spatial variables, first on a small ball and then by uniqueness on $\Omega$, gives
\[
 A_L(f)\equiv0\quad\Longleftrightarrow\quad
 W_f(y)^*J W_f(x)=0\quad(x,y\in\Omega).
\]
Taking the span of $W_f(\Omega)$ proves \eqref{eq:zero}. For fixed $S$ choose a matrix $T$ with kernel $S$. The corresponding system is $TW_f=0$.
\end{proof}

For every real $\nu$ we have
\begin{equation}\label{eq:negative}
 q_{\nu,L}(f)=0\ \Longleftrightarrow\ A_L(f)\equiv0,\qquad
 Q_{\nu,L}=\{f:A_L(f)\equiv0\}\quad(\nu<0).
\end{equation}
The first assertion follows from continuity and positivity of the weight. For the second take $x_n\to\partial\Omega$. The standard involutions satisfy
\[
 h(\phi_{x_n}y)=\frac{h(x_n)h(y)}{|h(y,x_n)|^2}=h(\phi_y x_n).
\]
For each fixed $y\in\Omega$, the automorphism $\phi_y$ is proper and $h$ tends to zero at the boundary. Thus $h(\phi_{x_n}y)^\nu\to\infty$ when $\nu<0$. If $A_L(f)$ is nonzero somewhere, it is bounded away from zero on a small interior ball. Fatou's lemma there and \eqref{eq:change} give $q_{\nu,L}(f)=\infty$. The union in \eqref{eq:zero} need not be linear, as Proposition~\ref{prop:tube} shows.

\section{Conclusion}

The reverse estimate on the disc answers the Bloch-space question in \cite[Section~11(4)]{E06}. On the ball, two evaluations of $P$ decide whether cancellation preserves a positive test or prevents additivity. The latter obstruction persists for every nonzero measure in Theorem~\ref{thm:resonance}, independently of its boundary behavior. In higher rank, testing against bounded holomorphic functions recovers each active component for any nonzero finite measure. The matrix ball example shows how two functions in the null class can have a sum with infinite test even when the same functions are used for all weights.

\section*{Declarations}

\textbf{Data and code availability.} The proofs in this article require no external datasets. The main results have been formalized in Lean~4 using Mathlib. The source code and instructions for reproducing the verification are available in the GitHub repository  \url{https://github.com/renhu9120/invariant-bloch-q-spaces}.

\textbf{Use of generative AI.} The authors used OpenAI tools, including Codex, to search the literature, check mathematical arguments, and Lean formalization. The authors take full responsibility for the mathematical arguments, the formalization, and the final text.

\end{document}